\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[sc]{mathpazo}
\usepackage[width=161mm,height=244mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\usepackage[hidelinks,pdfauthor={Johnny Paglino},
  pdftitle={Trusting an Expert about a Question}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathrm{TT}}
\newcommand{\V}{\mathrm V}
\newcommand{\M}{\mathrm V_{\mathrm m}}
\newcommand{\K}[1]{\mathrm V_{#1}}
\newcommand{\one}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}[1]{\one_{\{#1\}}}
\newcommand{\idn}[1]{\texttt{\small #1}}
\newcommand{\loss}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\begin{document}
\begin{center}
  {\LARGE\bfseries Trusting an Expert about a Question\par}
  \vspace{8pt}
  {\large Johnny Paglino\par}
\end{center}
\begingroup\renewcommand{\thefootnote}{}\footnotetext{\hspace{-1.8em}Independent. ORCID: \href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.}\endgroup
\begin{abstract}
\noindent
An expert's estimates about a question, that is, about a finite partition, may be
trusted in the following sense: given that the expert's estimate of a quantity is at least $t$, one's own
expectation of it is at least $t$. Dorst, Levinstein, Salow, Husic and Fitelson
conjectured that this Total Trust is equivalent to Value: in every decision
problem about the question, following the expert's advice is expected to do at
least as well as any fixed option. We disprove the conjecture. Four points and
three cells suffice, even when the expert has a unique best option at every point.
If advice depends only on the expert's cell probabilities, the two properties are
equivalent when these probabilities lie on a line, in particular for two cells.
Trust about the finer partition by cell and expert opinion suffices for any number of cells.
For every $k\ge1$ there is an expert about three cells whose advice is never worse
than a fixed option in problems with at most $k$ options, but is worse in a problem with $k+1$.
For $k\ge2$, the supremum of the loss with such an expert, for payoffs in $[0,1]$, lies in $[1/2,0.7035)$.
\end{abstract}

\section{The problem}

On a finite set $\Omega$ let $\pi$ be a prior probability and $P$ a
probability kernel, called a \emph{frame}. At $w$ the expert's belief
is the entire distribution $P_w$. Zero weights are allowed. A question is a partition $Q$, given by
the fibres of a map $q\colon\Omega\to T$. Use the attained labels as $T$.
The expert's \emph{opinion} about $Q$ at $w$ is the marginal
$x_w=(P_w(q=a))_{a\in T}\in\Delta(T)$. A real payoff $X$ is $Q$-measurable
if it is constant on each cell. We identify it with its vector of cell
values, so $\E_{P_w}X=x_w\cdot X$.

\emph{Total Trust about $Q$}, written $\T(Q)$, requires for every such $X$
and every real $t$ that
\[
  \E_\pi(X\mid A)\ge t\quad\text{if }\pi(A)>0,
  \qquad A=\{w:\E_{P_w}X\ge t\}.
\]
Equivalently, including null events, the requirement is
\begin{equation}\label{sum}
  \sum_{w\in A}\pi(w)(X(w)-t)\ge0 .
\end{equation}
A menu consists of finitely many $Q$-measurable options $O_1,\ldots,O_n$.
A strategy $S$ selects an index at each point and pays $F(w)=O_{S(w)}(w)$.
It is \emph{recommended} if $S(w)$ maximizes $x_w\cdot O_i$ over $i$ at
every point, including null points, and \emph{strictly recommended} if
$S(w)$ is the unique maximizer at each $w$. We distinguish two restrictions on $S$.
\[
\begin{array}{ll}
 \text{respects beliefs} & P_v=P_w \ \Longrightarrow\ S(v)=S(w),\\
 \text{depends only on the marginal} & x_v=x_w \ \Longrightarrow\ S(v)=S(w).
\end{array}
\]
\emph{Value about $Q$}, written $\V(Q)$, requires that for every menu and
every recommended strategy respecting beliefs,
\begin{equation}\label{value}
       \E_\pi F\ge \E_\pi O_j \qquad\text{for every fixed option }j .
\end{equation}
Neither $S$ nor $F$ need be constant on cells. \emph{Marginal Value}
$\M(Q)$ restricts this test to strategies depending only on the marginal.
Write $\K{k}(Q)$ for the same test with $n\le k$, counting the rival $j$.
A strategy is \emph{safe} if it satisfies \eqref{value}. Safety tests
use arbitrary real payoffs. Only the loss bounds restrict their range.

Dorst, Levinstein, Salow, Husic and Fitelson (2021) ask when trust in an
expert's estimates warrants following their advice. They prove the equivalence
for the partition into singletons \cite[Theorem~2.2]{Dorst} and conjecture
$\T(Q)\iff\V(Q)$ for every partition. In footnote~65 they write that
``it's the left-to-right direction which is open.'' It is false
even with strict rankings.

\smallskip
{\small\noindent
In \cite[p.~32, nn.~63--64]{Dorst} measurability concerns $X$ and each $O$.
In their notation the conditions read
``if $X$ is such that for all $w,w'$ in the same $Q$-cell,
$X(w)=X(w')$, then $\E_\pi(X\mid\E(X)\ge t)\ge t$'' and
``if for all $O\in\mathcal O$, $O(w)=O(w')$ whenever $w$ and $w'$ are in
the same $Q$-cell, then if $S$ is recommended for $\mathcal O$,
$\E_\pi(S)\ge\E_\pi(O)$, for any $O\in\mathcal O$.''
Page~8 requires strategies to respect beliefs. Here $\E_\pi(S)$ means $\E_\pi F$.\par}

\begin{proposition}\label{binary}
$\V(Q)\Rightarrow\M(Q)\Rightarrow\K{2}(Q)\Rightarrow\T(Q)$.
Conversely, under $\T(Q)$ a recommended strategy for two options is
safe if it chooses the same index at all points of indifference.
\end{proposition}
\begin{proof}
Equal beliefs give equal marginals, yielding the first implication. The
second is a restriction. For the third offer $X$ and the constant $t$,
choosing $X$ exactly on $A$. This marginal strategy is recommended, and
its gain over $t$ is the left side of \eqref{sum}.

For the converse label the options so that ties go to $O_1$. Put
$D=O_1-O_2$. The gain over $O_2$ is $D$ where $x_w\cdot D\ge0$ and zero
elsewhere, so use \eqref{sum} at zero. The gain over $O_1$ is $-D$ where
$x_w\cdot(-D)>0$ and zero elsewhere. If this set is nonempty, apply
\eqref{sum} to $-D$ at its smallest strictly positive expert estimate.
\end{proof}

A unique maximizer depends only on the marginal, which fixes all
expected payoffs. A marginal strategy may resolve a tie differently at
different opinions. Section~4 shows why this matters.

\section{Four points and three cells}

\begin{theorem}\label{counter}
There is a four-point space with a three-cell partition satisfying $\T(Q)$
and even $\K{2}(Q)$ on which both $\M(Q)$ and $\V(Q)$ fail. Three options
suffice for failure, with all three expected values distinct at each point.
\end{theorem}
\begin{proof}
Take $\Omega=\{0,1,2,3\}$ with $q=(A,B,C,B)$. Here are the prior,
kernel and opinions, followed by the expert's scores for the options
\[
 U=(-228,-117,693),\qquad V=(18,-213,711),\qquad Z=(0,0,0)
\]
in cell order $A,B,C$. The last column gives the realized payoff.
\begin{center}
\small
\begin{tabular}{@{}ccclrrrr@{}}
\toprule
$w$ & $\pi(w)$ & $P_w$ & $x_w$ & $U$ & $V$ & $Z$ & $F(w)$\\
\midrule
0 & $3/15$ & $(1,0,0,0)$ & $(1,0,0)$ & $-228$ & $\mathbf{18}$ & $0$ & $18$\\
1 & $4/15$ & $(0,2,1,3)/6$ & $(0,5,1)/6$ & $\mathbf{18}$ & $-59$ & $0$ & $-117$\\
2 & $2/15$ & $(0,0,1,0)$ & $(0,0,1)$ & $693$ & $\mathbf{711}$ & $0$ & $711$\\
3 & $6/15$ & $(3,0,2,6)/11$ & $(3,6,2)/11$ & $0$ & $\mathbf{18}$ & $0$ & $-213$\\
\bottomrule
\end{tabular}
\end{center}
The unique recommendations are $(V,U,V,V)$. Thus
\[
 \E_\pi F=\frac{54-468+1422-1278}{15}=-18
 ,\qquad
 (\E_\pi U,\E_\pi V,\E_\pi Z)=(-156/5,-218/5,0).
\]
Replacing $Z$ by the constant $-1$ removes the tie between the two
losers at point 3 and leaves a loss of $17$ with strict rankings.

To check \eqref{sum}, let $(a,b,c)$ be the cell values of $X-t$ and
write $a_+=\max(a,0)$. The left side times $15$ is
\begin{equation}\label{positive}
  3a_+ + 2c_+ + b(4I_1+6I_3),\qquad
  I_1=\ind{5b+c\ge0},\quad I_3=\ind{3a+6b+2c\ge0}.
\end{equation}
If $b\ge0$ this is nonnegative. If $b<0$ and $I_1=1$, then
$2c_+\ge-10b$, enough to cover both negative terms. If $b<0$ and
$I_1=0$, the only possible cost is $6b$ when $I_3=1$, in which case
$3a_++2c_+\ge3a+2c\ge-6b$.

This argument still works if either indicator is set to zero at equality.
At points 0 and 2 equality already means zero contribution. In any binary menu,
for rival $O_j$ let $(a,b,c)$ be the other option minus $O_j$ and take
indicators of choosing that option. Then \eqref{positive} is $15$ times
the gain over $O_j$, including any tie choices. This proves $\K{2}(Q)$.
\end{proof}

\noindent\textbf{Half-spaces and choice regions.}
Identify each answer with its vertex of the simplex. For a half-space
$H=\{x:x\cdot X\ge t\}$, \eqref{sum} says that the conditional distribution
of the answer given $x_w\in H$ belongs to $H$ whenever defined.
Every affine half-space on the simplex has this form. The region where
one option wins against two rivals is an intersection of two such sets.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{ink}{RGB}{33,57,75}
\definecolor{sea}{RGB}{165,217,209}
\definecolor{sand}{RGB}{251,226,174}
\definecolor{sky}{RGB}{222,232,244}
\foreach \shift in {0,7.45}{
\begin{scope}[xshift=\shift cm]
\coordinate (A) at (0,0);
\coordinate (B) at (6,0);
\coordinate (C) at (3,5.19615);
\coordinate (D) at ({3+3*3/19},{5.19615*16/19});
\coordinate (E) at ({6-3*13/90},{5.19615*13/90});
\coordinate (G) at ({6*6/77},0);
\coordinate (L) at ({6*41/57},0);
\coordinate (J) at ({6*(9699/16093)+3*(2815/16093)},{5.19615*(2815/16093)});
\coordinate (X) at (5.5,{5.19615/6});
\coordinate (Y) at ({42/11},{5.19615*2/11});
\ifdim\shift pt=0pt
  \fill[sea] (B)--(D)--(L)--cycle;
  \draw[ink,dashed,thick] (D)--(L);
  \node at (4.50,1.82) {$U$};
  \node at (2.42,1.85) {$V$};
\else
  \fill[sky] (A)--(G)--(J)--(D)--(C)--cycle;
  \fill[sea] (D)--(J)--(E)--cycle;
  \fill[sand] (G)--(J)--(E)--(B)--cycle;
  \draw[ink,thick] (D)--(J)--(E) (J)--(G);
  \node at (4.50,1.82) {$U$};
  \node at (2.42,1.85) {$V$};
  \node at (3.55,0.36) {$Z$};
\fi
\draw[ink,thick] (A)--(B)--(C)--cycle;
\foreach \pt in {A,C,X,Y} \fill[ink] (\pt) circle (1.8pt);
\node[below] at (A) {$A=x_0$};
\node[below] at (B) {$B$};
\node[above] at (C) {$C=x_2$};
\node[right=1pt] at (X) {$x_1$};
\node[left=1pt] at (Y) {$x_3$};
\end{scope}}
\end{tikzpicture}
\end{center}

\noindent
On the left, only $x_1$ satisfies $x\cdot U\ge x\cdot V$, and the true
answer there is $B$. Indeed $U(B)>V(B)$. On the right the original
three options divide the triangle into regions of optimality. Only $x_1$
lies in the region for $U$, yet $B$ lies outside it since $U(B)<Z(B)$.
The two tests have the same selected points here. What changes is the
constraint on their conditional distribution. In particular, the test
against $Z$ alone includes $x_2$, where $U(C)=693$, as well as $x_1$.
It also includes $x_3$ at equality. Notice that points 1 and 3 share
cell $B$, but $F$ takes values $-117$ and $-213$ there.

\smallskip
\noindent\textbf{Positive probabilities.}
All the kernel entries can be made positive. Replace $P_w$ by
$(1-\alpha)P_w+\alpha\pi$ with $0<\alpha<1$ small enough to preserve
the strict rankings for the $-1$ variant. The gain is unchanged.
To see that $\K{2}$ persists, let $D$ be the difference of two options,
and let $E$ be the set where a recommended marginal strategy for the new kernel chooses the first.
Put $c=-\alpha\E_\pi D/(1-\alpha)$. The same selection is recommended
under the old kernel for $D-c$ versus zero, and remains marginal. Hence
$\sum_E\pi(w)(D(w)-c)\ge0$ and $\sum_{E^c}\pi(w)(D(w)-c)\le0$.
If $c\ge0$ the first inequality gives $\sum_E\pi(w)D(w)\ge0$.
If $c<0$ the second gives it since $\E_\pi D>0$. Interchange the
options for the other comparison.

\section{When trust suffices}

\begin{theorem}[Opinions on a line]\label{line}
If all $x_w$ lie on an affine line, then $\T(Q)\iff\M(Q)$. This includes
partitions with at most two cells.
\end{theorem}

The two-cell case is the binary forecasting result of Kleinberg, Paes Leme,
Schneider and Teng (2023) \cite[Theorem~8]{Kleinberg} in the absence of ties.
We give the argument for a line in any simplex, allowing ties resolved as a
function of the opinion.

\begin{proof}
Assume $\T(Q)$, fix a recommended marginal strategy and fix a rival $O$.
If all opinions coincide, the chosen option is constant across points and
\eqref{sum} for its difference from $O$ at zero suffices. Otherwise choose
a cell indicator $Y$ for which $s(w)=x_w\cdot Y$ varies. On the line,
$s$ determines the opinion and each expected payoff is affine in $s$.
Write $s_1<\cdots<s_m$ for the attained coordinates.

Here is the use of trust on a ray. If the expected value of a cell payoff
$D$ has nonnegative slope and is nonnegative at $s_i$, then
\begin{equation}\label{ray}
  \sum_{s(w)\ge s_i}\pi(w)D(w)\ge0 .
\end{equation}
Apply \eqref{sum} to $D+\delta Y$ at its estimate at $s_i$. For
$\delta>0$ the estimate is strictly increasing, so the selected ray is
exactly the one in \eqref{ray}. Let $\delta\downarrow0$. For a nonpositive
slope use $D-\delta Y$ to get the corresponding lower ray $s(w)\le s_i$.

Let $G_i$ be the option chosen at $s_i$. The estimate of $G_{i+1}-G_i$
is nonpositive at $s_i$ and nonnegative at $s_{i+1}$, so the slopes of
the $G_i$ are nondecreasing. Split the list after the last slope at most
that of $O$, say after $h$ terms, allowing either part to be empty.
For $i>h$ and $i\le h$, respectively, use the identities
\[
\begin{aligned}
 G_i-O&=(G_{h+1}-O)+\sum_{\ell=h+1}^{i-1}(G_{\ell+1}-G_\ell),\\
 G_i-O&=(G_h-O)+\sum_{\ell=i}^{h-1}(G_\ell-G_{\ell+1}).
\end{aligned}
\]
Use only the rows with a nonempty part. In the expectation of $F-O$,
the first row contributes $G_{h+1}-O$ on the upper ray starting at
$s_{h+1}$ and each successive difference on the upper ray starting at
$s_{\ell+1}$. Each has nonnegative slope and nonnegative estimate at
that endpoint by optimality. The second row gives lower rays ending at
$s_h$ and $s_\ell$, with nonpositive slopes and nonnegative endpoint
estimates. Summing the ray inequalities proves safety. The reverse
direction is Proposition~\ref{binary}. Two cell probabilities sum to one,
so their vectors are collinear.
\end{proof}

\begin{lemma}[Measurable payoff of following]\label{meas}
Assume $\T(Q)$. For a menu of $Q$-measurable options, a recommended
marginal strategy is safe if $F$ is also $Q$-measurable.
\end{lemma}
\begin{proof}
Maximize $x_w\cdot(O_i-F)$ over all $i$ and all $w$ with $\pi(w)>0$,
and call the maximum $M$. Among maximizing pairs take one whose opinion
$x$ has largest Euclidean norm. At that point we may take $O_i$ to be
the chosen option $G$, by optimality. Put $D=G-F$.

Regard $x$ itself as a payoff, worth $x_a$ on cell $a$. For all small
$\delta>0$ the test of $D+\delta x$ at $M+\delta\|x\|^2$ selects, up to
null points, exactly the points with opinion $x$. Indeed strict shortfalls
from $M$ persist by finiteness. Any other opinion $y$ attaining $M$ for
$D$ satisfies $\|y\|\le\|x\|$, hence $y\cdot x<\|x\|^2$ if $y\ne x$.
On this event, of positive prior mass, $D=0$ almost surely because
the strategy depends only on the opinion. Total Trust followed by
$\delta\downarrow0$ gives $0\ge M$. Thus $F-O_j$ has nonnegative estimate
at every point of positive mass for every $j$. Apply \eqref{sum} at zero.
\end{proof}

\begin{theorem}[Joint refinement]\label{joint}
Let $Q^+$ be the partition by $(q(w),x_w)$. Then
$\T(Q^+)\Rightarrow\M(Q)\Rightarrow\T(Q)$. For the singleton partition,
Total Trust and Value for belief-respecting strategies are equivalent
\cite[Theorem~2.2]{Dorst}.
\end{theorem}
\begin{proof}
For a recommended marginal strategy, $F$ and all options are constant
on the cells of $Q^+$. Equal $Q^+$-marginals give equal $Q$-marginals
by summation, so the strategy also depends only on the finer marginal.
Apply Lemma~\ref{meas} to $Q^+$, then Proposition~\ref{binary} for the
other implication. For singletons the refinement adds nothing and the
marginal is the full belief.
\end{proof}

\noindent\textbf{Ties and the full belief.}
The difference between the two restrictions on strategies matters even
for two cells. Take $q=(A,B,A)$, $\pi=(1,2,1)/4$ and
\[
 P_0=(1,1,0)/2,\qquad P_1=(0,1,1)/2,\qquad P_2=(0,0,1).
\]
For shifted cell values $(a,b)$ the trust sum times four is
$(a+2b)\ind{a+b\ge0}+a_+\ge0$, since $a_+\ge a$.
Between $0$ and $(1,-1)/2$, choose zero at point 0 and the other option
elsewhere. This respects beliefs and is recommended. It splits a tie at
the same marginal, paying $-1/8$ in expectation against two fixed means
of zero. Thus Theorem~\ref{line} cannot give $\V(Q)$. This example also
shows why the proof uses sums over rays. On the interval
$[0.49,0.51]$ of reported probabilities of $A$, the conditional frequency
of $A$ is $1/3$, outside the interval.

Even $\T(Q^+)$ cannot guarantee $\V(Q)$. Take $q=(A,A,B)$,
$\pi=(1,1,2)/4$, $P_0=P_1=(1,0,1)/2$ and $P_2=(0,1,1)/2$.
The common marginal $(1,1)/2$ equals the prior marginal, so $Q^+=Q$
and every nonempty threshold event is the whole space with the correct
mean. Choose zero on $A$ and $(1,-1)$ on $B$. The options tie everywhere.
This belief-respecting recommendation pays $-1/2$ in expectation against
zero, even though $F$ is $Q$-measurable.

\begin{corollary}\label{minimal}
Failure of $\M(Q)$ under $\T(Q)$ requires at least three cells and four
points. The same holds for a loss with unique recommendations.
\end{corollary}
\begin{proof}
Theorem~\ref{line} forces at least three cells. With at most three points
they must be singletons, so Theorem~\ref{joint} applies. A unique
recommendation is marginal.
\end{proof}

\section{A criterion for marginal Value}

Let $R$ consist of the opinions occurring with positive prior probability.
For $x\in R$ put $v_x(a)=\pi\{w:x_w=x,\ q(w)=a\}$. If the strategy
chooses option $g_x$ at $x$, its gain over a fixed rival $r$ is
\begin{equation}\label{gain}
    \sum_{x\in R} v_x\cdot(g_x-r).
\end{equation}
We can therefore subtract $r$ from every option and take the rival to
be zero. There is no restriction on the range of the translated options
in the definition of safety.

Conversely, take distinct opinions $x\in R$ and nonnegative vectors $v_x$
of positive mass, normalized so their entries total one. On $T\times R$ set
\begin{equation}\label{realize}
 q(a,x)=a,\qquad \pi(a,x)=v_x(a),\qquad
 P_{(a,x)}(b,y)=\ind{x=y}x_b .
\end{equation}
This realizes the data. Here two points have the same full belief exactly
when they have the same marginal. Thus both strategy restrictions agree
in the constructions below.

\begin{theorem}[Morris and Shin {\cite[Theorem~3.1]{Morris}}]\label{flow}
Marginal Value holds if and only if there exist $\nu_x,\lambda_{xy}\ge0$
for $x,y\in R$ such that
\begin{equation}\label{balance}
   v_x=\Big(\nu_x+\sum_{y\in R}\lambda_{yx}\Big)x
                         -\sum_{y\in R}\lambda_{xy}y \qquad (x\in R).
\end{equation}
\end{theorem}
\begin{proof}
Regard the opinions as messages in the criterion of Morris and Shin.
With rival zero, the possible chosen vectors $g_x\in\R^T$ are exactly
the solutions of
\[
       x\cdot g_x\ge0,\qquad y\cdot(g_y-g_x)\ge0\qquad(x,y\in R).
\]
Necessity follows by recommendation. Conversely offer zero and one option
$g_x$ for each $x$. At every point with opinion $x\in R$ choose its
designated index. At each remaining opinion choose a single maximizing
index for all its points. This handles null points without splitting a tie
at a repeated opinion.

Thus $\M(Q)$ says precisely that $\sum_x v_x\cdot g_x$ is nonnegative
on this polyhedral cone. By the homogeneous Farkas lemma this is equivalent
to the identity of linear forms
\[
 \sum_x v_x\cdot g_x
   =\sum_x \nu_x\,x\cdot g_x+
     \sum_{x,y}\lambda_{xy}\, y\cdot(g_y-g_x)
\]
for nonnegative coefficients. Comparing the coefficients of each $g_x$
gives \eqref{balance}, and the identity proves sufficiency directly.
\end{proof}

The proof also shows that $\K{|R|+1}(Q)$ implies $\M(Q)$ for any fixed frame.

\smallskip
\noindent\textbf{Why $\K{2}(Q)$ is stronger than $\T(Q)$.}
Here is a failure caused by choosing differently at distinct tied opinions.
In \eqref{realize} use $x_0=(2,1,1)/4$, $x_1=(1,2,1)/4$, $x_3=(1,1,2)/4$
and $x_2=(x_1+x_3)/2$. Take
\[
   5(v_{x_0},v_{x_1},v_{x_2},v_{x_3})
       =(2x_0,\,2x_1-x_0,\,x_0,\,2x_3-x_0).
\]
These masses are nonnegative and sum over opinions and answers to one.
Put $a_i=x_i\cdot(X-t)$ and $I_i=\ind{a_i\ge0}$. Five times the trust sum
is $2(a_1)_++2(a_3)_++a_0(2I_0-I_1+I_2-I_3)$. The last term is
nonnegative for $a_0\ge0$, and also for $a_0<0$ since
$I_2\le I_1+I_3$ by the midpoint identity. Yet against zero,
$D=(-3,1,1)$ scores $-1$ at $x_0$ and zero at the other three opinions.
Choosing $D$ only at $x_2$ is a recommended marginal rule worth $-1/5$.

\section{\texorpdfstring{From $k$ options to $k+1$}{From k options to k+1}}

For comparison of two experiments the gap between two actions and
many is classical. Bertschinger and Rauh (2014) \cite{Bert} exhibit it
for three states. They report Stein's separation of decision orders
only up to the number of states \cite[after Lemma~14]{Bert}. See also
Torgersen \cite[p.~228]{Torgersen}. For three states this covers only the step from two to three. Here the comparison is with
a fixed option and the expert may be miscalibrated. If $v_x$ were always
a multiple of $x$, every term in \eqref{gain} would be nonnegative.
The construction uses the rigidity of adjacent affine pieces familiar
from Johansen's work on extremal convex functions \cite{Johansen}.

\begin{theorem}\label{next}
For each integer $k\ge1$, some three-cell frame satisfies $\K{k}(Q)$
but fails $\K{k+1}(Q)$ with a strictly recommended strategy. For $k\ge2$
one can use $2k$ opinions. In these frames safety up to $k$ also holds
for every recommended strategy respecting beliefs.
\end{theorem}
\begin{proof}
For $k=1$ every one-option menu is safe. On three singletons take prior
$(1,0,0)$ and constant belief $(0,1,0)$. With zero and $(-1,1,0)$, following pays $-1$.

Let $k\ge2$. Use affine coordinates $(s,t)$ in the plane of the probability
triangle. Every affine function there is the expected payoff of the
option given by its values at the three vertices. Put
\[
 h_i=2i-k,\quad p_i=(h_i,h_i^2)\quad(0\le i\le k),\qquad
 r_i=(h_i,h_i^2-1)\quad(1\le i<k).
\]
These are the $2k$ opinions. Choose the coordinates so all these points
have each probability at least $1/6$, by shrinking the configuration
toward the barycentre. For $1\le i\le k$ define
\[
 \ell_i(s,t)=(h_{i-1}+h_i)s-h_{i-1}h_i-t .
\]
Then $\ell_i(p_j)=-4(j-i+1)(j-i)$ vanishes at the two adjacent points
$p_{i-1},p_i$ and is at most $-8$ elsewhere on the list of $p_j$.
At $r_j$ its value is one greater.

Draw arrows $p_i\to p_{i-1}$ for $1\le i\le k$, and
$p_i\to r_i$, $p_{i+1}\to r_i$ for $1\le i<k$.
Write $d_x$ for the number entering $x$, and let $N_x=24$ at the $p_i$
and $0$ elsewhere. Using probability vectors in the next formula, set
\[
 w_x=(N_x+d_x)x-\sum_{x\to y}y,\qquad
 v_x=w_x-\ind{x=r_1}\delta r_1,\qquad \delta=4/5.
\]
At $p_i$ every coordinate before subtraction of outgoing vectors is at
least four and at most three vectors leave. At $r_i$ we have $w_{r_i}=2r_i$.
Hence all entries of $v_x$ are positive. Normalize by their total in
\eqref{realize}. We omit this common factor when checking signs.

Translate a menu so that the rival is zero. Denote the chosen affine
function at $x$ by $g_x$ and the maximum there by $\phi(x)=g_x(x)\ge0$.
As in \eqref{balance}, collecting terms gives
\begin{equation}\label{slacks}
 B:=\sum_x w_x\cdot g_x
   =24\sum_{i=0}^k\phi(p_i)+\sum_{x\to y}\bigl(\phi(y)-g_x(y)\bigr).
\end{equation}
All terms on the right are nonnegative. The gain with the perturbed
weights is $B-\delta\phi(r_1)$.

\emph{Safety.} Denote the bracket for $x\to y$ in \eqref{slacks} by
$\beta_{xy}$. With at most $k$ options we show $\phi(r_1)\le5B/4$.
Since zero is offered, among $g_{p_1},\ldots,g_{p_k}$ either one is
zero or two coincide.

If $g_{p_i}=0$, put $h=\min(i,k-1)$. Then $\phi(r_h)=\beta_{p_i r_h}$.
Otherwise take $i<j$ with $g_{p_i}=g_{p_j}=g$, and set $h=i$, $n=j-i$.
The point $y=(n p_{i-1}+p_j)/(n+1)$ has coordinates
$(h_i,h_i^2+4n)$, so
$r_i=(1+1/(4n))p_i-y/(4n)$. Since $g(p_j)=\phi(p_j)\ge0$ and
$g(p_{i-1})\ge-\beta_{p_i p_{i-1}}$, evaluation gives
\[
 \phi(r_i)=g(r_i)+\beta_{p_i r_i}
 \le \tfrac54\phi(p_i)+\frac{\beta_{p_i p_{i-1}}}{4(n+1)}
                  +\beta_{p_i r_i}.
\]
In either case descend from $a=h$ to $2$. Evaluating
$r_{a-1}=r_a+p_{a-1}-p_a$ under $g_{p_a}$ gives
\[
 \phi(r_{a-1})\le \phi(r_a)+\phi(p_{a-1})+\beta_{p_a r_{a-1}},
\]
since $g_{p_a}(p_a)\ge0$. The descent uses distinct arrows and only
$\phi(p_1),\ldots,\phi(p_{h-1})$ in addition to the initial bound.
None of these terms occurred in that bound. By \eqref{slacks} their
combined cost, including the initial bound, is at most $5B/4$.
This works for every marginal choice at a tie.

\emph{Loss.} Offer $0,\ell_1,\ldots,\ell_k$. Choose $\ell_1$ at $p_0$
and $\ell_i$ at $p_i$ and at $r_i$ whenever defined. The evaluations
above show that these are maximizing choices, all the $p_i$ have maximum
zero, and each choice at an arrow's tail is also optimal at its head.
Thus $B=0$ and $\phi(r_1)=1$, giving gain $-\delta$. Adding the constant
$\gamma(k+1-i)$ to $\ell_i$ favours precisely the choices specified
among tied maxima. Take $\gamma=\delta/(48k(k+1))$. The old strict
gaps are at least one and $k\gamma<1$. The total mass before normalization
is $24(k+1)-\delta$ since the arrow terms cancel. The gain therefore
increases by at most $24(k+1)k\gamma=\delta/2$ and is still negative.
\end{proof}

\section{A loss approaching one half}

Define the loss to an offered rival $r$ by $\loss=\E_\pi r-\E_\pi F$.
A positive loss in Theorem~\ref{next} need not be large once payoffs
are scaled into $[0,1]$. Allowing more options gives a uniform lower bound.

\begin{theorem}\label{half}
For every integer $k\ge0$ and every $\eps>0$ there is a three-cell frame
satisfying $\K{k}(Q)$ and a menu of more than $k$ options in $[0,1]^3$
with a strictly recommended strategy and a rival giving
$\loss\ge 1/2-\eps$. In this construction safety up to $k$ holds also for
all recommended strategies respecting beliefs.
\end{theorem}
\begin{proof}
The construction uses close pairs of opinions. A pair is harmless when the same
option is chosen at both points. A comparison of distinct payoff vectors
can separate at most two pairs, but a large enough menu can separate them all.

\emph{Opinions.} Choose
\[
 e=\min(1/16,\eps/8),\quad m\in\mathbb N,\quad m>24k^2/e^2,\quad
 h=e/(2m),\quad \delta=h^3/6 .
\]
For $0\le i<m$ put $s_i=ih$ and set $z_i=p(s_i,0)$,
$z_i'=p(s_i,\delta)$, where
\[
 p(s,d)=\left(\frac{1-e-s-s^2-d}{2},\
              \frac{1-e-s+s^2+d}{2},\ e+s\right).
\]
Since $0\le s_i<e/2$ and $0<\delta<e$, all coordinates are at least
$e$. In the affine coordinates $(x_3-e,x_2-x_1)$, the segments
$[z_i,z_i']$ are vertical, from height $s_i^2$ to $s_i^2+\delta$.
No line meets three. A vertical line meets at most one. If a line met
three at abscissas $a<b<c$, its height at $b$ would be at least the
chord height $b^2+(b-a)(c-b)\ge b^2+h^2>b^2+\delta$.

\emph{Weights.} Include the three vertices $u_1,u_2,u_3$ as opinions.
With $\beta=(1-e)/m$, define the masses for \eqref{realize} by
\begin{equation}\label{pairs}
 v_{z_i}=\beta\,z_i(2)u_2,\quad v_{z_i'}=\beta\bigl(z_i-z_i(2)u_2\bigr),
 \qquad v_{u_a}=(e/3)u_a .
\end{equation}
Here $z_i(2)$ is the second coordinate. A pair contributes $\beta z_i$
in total, so these vectors are nonnegative and have total mass one.
Conditional on the first opinion of a pair, answer 2 is certain.
Conditional on the second, it is impossible.

\emph{Small menus.} Take any menu with a rival and at most $k$ options, and subtract the rival.
For the translated vectors $\ell$ put $H_a=\max_\ell\ell(a)\ge0$ and
$H=\sum_a H_a$. The vertices contribute $eH/3$ to the gain. Any vector
$\ell$ chosen at an interior opinion $x$ satisfies
\[
  0\le x\cdot\ell\le x_a\ell(a)+H,\qquad\text{so}\qquad
  \ell(a)\ge-H/e\quad\text{for each }a.
\]
If one vector $\ell$ is chosen throughout a pair, its contribution is
$\beta z_i\cdot\ell\ge0$. If distinct vectors are chosen, their difference
has opposite weak signs at the two ends by optimality. Their equality
line therefore meets the segment, possibly at an endpoint. Identical
payoff vectors count as one, and a nonzero constant difference cannot
change sign. Thus at most $2\binom{k}{2}$ pairs can be split. Each costs
at most $\beta H/e$, and the gain is at least
\[
   H\left(\frac e3-\frac{k(k-1)(1-e)}{me}\right)\ge0 .
\]

\emph{A menu splitting every pair.} Set $\eta=\delta/2$ and define
\[
 d_i=(1-2es_i-s_i^2,\ -1-2es_i-s_i^2,\ 2s_i(1-e)-s_i^2).
\]
Use rival $r=(0,1,0)$ and the $m$ further options
$O_i=r+(d_i+\eta\one)/(1+2e)$, where $\one$ is the constant one vector.
These all lie in $[0,1]^3$ because $0\le 2es_i+s_i^2\le5e^2/4\le e$,
$0\le2s_i(1-e)-s_i^2\le e$ and $0<\eta<e$.
The key identity is
\[
 d_i\cdot p(s,d)=-s^2-d+2s_i(e+s)-2es_i-s_i^2=-(s-s_i)^2-d.
\]
Thus $O_i$ uniquely wins at $z_i$ and $r$ uniquely wins at every $z_i'$.
At vertices $u_1,u_2,u_3$ the unique winners are $O_0,r,O_{m-1}$,
respectively, since the first coordinate of $d_i$ strictly decreases,
the second stays below $-\eta$, and the third strictly increases.

At $z_i$ the loss on answer 2 is at least
$(1-\eta)/(1+2e)\ge1-3e$. Also $z_i(2)\ge1/2-e$.
There is no loss at $z_i'$ and the vertices have total mass $e$ with
loss at least $-1$ per unit mass. Consequently
\[
 \loss\ge(1-e)(1/2-e)(1-3e)-e\ge 1/2-4e\ge1/2-\eps .
\]
Finally $m+1>k$ by construction, and the two strategy restrictions agree
by \eqref{realize}.
\end{proof}

\section{An upper bound for three cells}

\begin{theorem}\label{upper}
Suppose $Q$ has three cells and $\K{2}(Q)$ holds. For any finite menu
with cell payoffs in $[0,1]$, any recommended strategy and any offered
rival,
\[
   \loss\le 1/z\quad\text{whenever }z\ge1,\quad z\log z\le 1/2 .
\]
In particular, $\loss<0.7035$. The strategy in the conclusion can break
ties arbitrarily, even at points with the same full belief.
\end{theorem}
\begin{proof}
Write $p_a=\pi(q=a)$ and let $r_a$ be the rival's payoff on cell $a$.
For $b>0$ consider the prior mass of points in that cell where the
shortfall exceeds $b$,
\[
 D_a(b)=\pi\{w:q(w)=a,\ r_a-O_{S(w)}(a)>b\},
 \qquad A_a=\sum_{c\ne a}p_c(1-r_c).
\]
We claim $D_a(b)\le \min(p_a,A_a/b)$. The first bound is immediate.
For the second, form a comparison option $d$ with $d_a=-b$ and
$d_c=1-r_c$ for $c\ne a$. At each point counted by $D_a(b)$ this
vector dominates $O_{S(w)}-r$ coordinatewise, so
$x_w\cdot d\ge x_w\cdot(O_{S(w)}-r)\ge0$ by recommendation.
Consequently the binary strategy choosing $d$ over zero on
$E=\{w:x_w\cdot d\ge0\}$ chooses it at all these points. This strategy
is marginal. Its safety against zero gives
\[
 bD_a(b)\le b\,\pi(E\cap\{q=a\})
 \le\sum_{c\ne a}(1-r_c)\pi(E\cap\{q=c\})\le A_a .
\]

Since each positive shortfall is at most $r_a$, summing the lengths of
the intervals of thresholds below it bounds the signed loss by
$\sum_a\int_0^{r_a}D_a(b)\,db$. For $r_a>0$, split the integral at
$r_a/z$ to obtain
\[
 \int_0^{r_a}D_a(b)\,db
 \le p_a r_a/z+\int_{r_a/z}^{r_a} A_a\,\frac{db}{b}
 =p_a r_a/z+A_a\log z .
\]
For $r_a=0$ the same bound holds since the left side vanishes.
Put $Y=\sum_a p_a(1-r_a)$. Each summand of $Y$ appears twice in
$\sum_a A_a$. Hence
\[
 \loss\le (1-Y)/z+2Y\log z\le 1/z .
\]

For an exact bound take $u=70349/200000$. Direct multiplication gives
\[
 2u(1+u+u^2/2+u^3/6+u^4/24)>1 .
\]
Hence $z=1/(2u)<\exp(u)$ and $z\log z<1/2$, giving
$\loss\le0.70349<0.7035$.
\end{proof}

The comparison with $d$ is allowed even though its entries can lie
outside $[0,1]$. This is the only use of $\K{2}(Q)$, and \eqref{sum}
already gives it under $\T(Q)$. Shortfalls were indexed by points
because $S$ need not be determined by $x_w$.

For $k\ge2$ let $L_k$ be the supremum of $\loss$ over all three-cell
frames satisfying $\K{k}(Q)$, all finite menus in $[0,1]^3$, all
recommended marginal strategies and all offered rivals. Since
$\K{k}(Q)$ implies $\K{2}(Q)$, Theorems~\ref{half} and~\ref{upper} give
\[
          \tfrac12\le L_k\le 2W(1/2)<0.7035 .
\]
Indeed $z\log z$ increases from zero to infinity for $z\ge1$, so the
smallest bound in Theorem~\ref{upper} occurs at $z\log z=1/2$. Then
$\log z=W(1/2)$, where $W(t)$ is the nonnegative solution of
$W(t)\exp(W(t))=t$ for $t\ge0$, and $1/z=2\log z$. The lower bound
uses strictly recommended strategies even as $\eps$ tends to zero.
These estimates leave the exact supremum open.

\smallskip
\noindent\textbf{Related forecasting results.}
In the terminology of Kleinberg et al.\ \cite{Kleinberg}, a marginal
strategy acts on a forecast and its loss to the best fixed action is
external regret. For any fixed $k$, nonpositive regret on all menus of size at most $k$ still allows large regret on a larger menu. A related geometric feature appears in Rivkin, Okoroafor
and Kim \cite[Figure~4 and Theorem~4.8]{Rivkin}. On the line $x(1)=x(2)$
a proper loss can select either of $(1,0,0)$ and $(0,1,0)$ independently
at each report. They use this freedom for a statistical lower bound.
In Theorem~\ref{half} the two types of payoffs approach these vectors
as $e\downarrow0$, yet the maximizing choices are strict.

Zhao et al.\ \cite[Definition~3]{Zhao} require equality of predicted and
actual expected losses for every loss and every decision rule optimal for
some loss in the class. For finitely many opinions their exact two-action
condition already implies calibration, $v_x=\pi(x_w=x)x$. Indeed choose
a linear functional taking distinct values on $R$, avoiding finitely
many hyperplanes of coefficients. A two-action rule can choose action 1 precisely on any upper tail, by
comparing the functional with a threshold between values or below them
all. Use evaluation loss $\ell(c,i)=\ind{c=a,\,i=1}$. Equality gives
$\sum_{x\text{ in tail}}(v_x(a)-\pi(x_w=x)x_a)=0$. Subtract successive
tails to obtain calibration. Our test \eqref{value} compares the realized payoff
with fixed options.

The bounds on $L_k$ hold uniformly in $k$. We have not found this in the
literature, nor the four-point refutation, the $Q^+$ sufficient condition or
the $2k$-opinion construction. The search omitted the published versions
of Levinstein (2023) and Zhang (2026) and parts of Molinari's thesis (2024).

\section{Formal proofs}

All ten numbered results have a Lean~4 proof. The files are in the public repository
\begin{center}
\url{https://github.com/paglijoh-code/trusting-an-expert-palomar}
\end{center}
The statements are in \path{Challenge.lean}, in the namespace \idn{TrustingExpert}. The proofs contain no
\idn{sorry} and use only Lean's three standard axioms (\idn{propext}, \idn{Classical.choice}, \idn{Quot.sound}).
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
In this paper & In Lean\\
\midrule
Proposition~\ref{binary} & \idn{proposition\_binary}, \idn{proposition\_binary\_converse}\\
Theorem~\ref{counter} & \idn{theorem\_counter}, \idn{theorem\_counter\_distinct}\\
Theorem~\ref{line} & \idn{theorem\_line}, \idn{theorem\_line\_two\_cells}\\
Lemma~\ref{meas} & \idn{lemma\_meas}\\
Theorem~\ref{joint} & \idn{theorem\_joint}, \idn{theorem\_global}\\
Corollary~\ref{minimal} & \idn{corollary\_min}\\
Theorem~\ref{flow} & \idn{theorem\_flow}\\
Theorem~\ref{next} & \idn{theorem\_next}\\
Theorem~\ref{half} & \idn{theorem\_half}\\
Theorem~\ref{upper} & \idn{theorem\_upper}\\
\midrule
Examples on ties, Section~3 & \idn{example\_tie}, \idn{example\_tie\_two}\\
$\K{|R|+1}(Q)\Rightarrow\M(Q)$, Section~4 & \idn{enough\_options}\\
$\T(Q)\not\Rightarrow\K{2}(Q)$, Section~4 & \idn{trust\_not\_two}\\
Trust alone in Theorem~\ref{upper} & \idn{upper\_of\_trust}\\
Bounds with $W$, Section~7 & \idn{worst\_loss\_bounds}\\
\bottomrule
\end{tabular}
\end{center}
Theorems~\ref{next} and~\ref{half} are proved there for every number $N\ge3$ of cells. The variant of
Theorem~\ref{counter} with positive probabilities is formalized for the weight $1/100$ only
(\idn{counter\_positive}). The remark on the interval $[0.49,0.51]$ in Section~3 and the comparisons with the
literature are not formalized.

\medskip
\noindent\textbf{Earlier version.}
An earlier version of this paper, with other numbers for the results, has been on the author's website
(\href{https://johnnypaglino.com/papers/trusting-an-expert-draft-6.pdf}{draft~6}, 25 November 2026).

\smallskip
\noindent\textbf{Use of AI.}
The results were discovered with AI research tools, directed by the author. The
text of this paper was written mainly by AI tools, and AI systems also wrote the
Lean proofs and searched the literature.

\smallskip
\noindent\textbf{Checks.}
The author has read the abstract and the introduction, and relies on the Lean
proofs and on checks by AI referees for the rest. No person has checked the
proofs line by line, and there has been no peer review by a journal.

\end{document}